\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathcal D}
\newcommand{\calL}{\mathcal L}
\newcommand{\calK}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\calC}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\title[Superreflexivity and compact perturbations]{A uniformly convex Banach space with the hereditary scalar-plus-compact property}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{26 December 2026}
\subjclass[2020]{46B03, 46B10, 46B20, 47B07}
\keywords{Uniform convexity, operators on subspaces, scalar-plus-compact property, complex interpolation}

\begin{document}
\begin{abstract}
We construct, over either scalar field, an infinite-dimensional uniformly convex Banach space with a bimonotone Schauder basis such that every bounded operator from a closed subspace into the space is a compact perturbation of a scalar multiple of the inclusion. We use a norm on boundary functions in which the choice of a chain is made before integration. A square sum over disjoint intervals gives an approximation of the boundary values of analytic functionals by functionals on successive sets of seminorms. We choose the length of the final chain after the cost of this approximation is known.
\end{abstract}
\maketitle

\section{Introduction}

Write $\F=\R$ or $\C$. For a closed subspace $Y$ of a Banach space $X$, let
$\iota_Y:Y\to X$ be the inclusion. We write $\calL(Y,X)$ and $\calK(Y,X)$
for the bounded and the compact linear operators, respectively.

\begin{theorem}\label{main}
There is a separable infinite-dimensional uniformly convex Banach space $X$
over $\F$ with a bimonotone Schauder basis such that
\begin{equation}\label{spc}
 \calL(Y,X)=\F\iota_Y+\calK(Y,X)
 \qquad\text{for every closed subspace }Y\subseteq X.
\end{equation}
One can take the modulus of convexity to satisfy
$\delta_X(t)\ge t^4/64$ for $0\le t\le 2$.
\end{theorem}

In particular $X$ is superreflexive. Every infinite-dimensional closed subspace
$Y$ has one-dimensional Calkin algebra. Indeed, apply \eqref{spc} to
$\iota_Y T$ for $T\in\calL(Y)$. Also $X$ is hereditarily indecomposable,
since a projection with infinite-dimensional kernel and range cannot be
a scalar multiple of the identity plus a compact operator.

Argyros and Haydon \cite{AH} solved the scalar-plus-compact problem.
The question with variable domain occurs in Schlumprecht \cite[Q2]{Sch}.
Wang and Zhu \cite{WZ} give a reflexive real example and introduce a comparison
of two sequences of blocks using the almost orthogonal vectors of Odell and
Schlumprecht \cite{OS}. Hamad \cite{H} uses a block comparison for a different
purpose, the construction of an automorphic $\mathcal L_\infty$-space.
Our argument uses the chain coding and two successive selections of
\cite{WZ}. The use of a Hilbert space on part of the boundary is motivated
by Ferenczi's uniformly convex hereditarily indecomposable space \cite{F}.

We take the value at zero of an analytic function on the disc. On the right
semicircle we use a Hilbert norm. On the left semicircle we fix a chain
before integrating its absolute value. This order matters. In comparing
two chains we can then use the same common labels on the whole semicircle.
We also take a square sum over successive spatial intervals. This gives
the lower estimate \eqref{lower} and hence an upper estimate for sums of
functionals with successive supports.

For two blocks $x,y$ with $\norm{x}=1$ and $\dist(y,\F x)>0$, we need an
analytic functional $G$ which separates them at the centre, and an analytic
representative $U$ of $x$ for which $GU=0$ on the boundary. The functions
that can be used in a chain must also have their coefficients on successive
sets of indices. We impose this last condition only approximately, on one
semicircle. At error $\eta$ the cost $M$ of the approximation may be
arbitrarily large. The choice
\[
                  M/\eta\le n^{1/4}<2M/\eta
\]
gives $(\eta/M)n^{3/4}\le 2\sqrt n$ in the estimate of the vectors and
$M n^{1/4}\le\eta\sqrt n$ in the estimate of the functionals. No bound
on the growth of $M$ as $\eta$ decreases is required.

\section{Coefficients}

Let $\Gamma$ be a countable set with a fixed enumeration. We use its order
when speaking of successive vectors or intervals in $\Gamma$. For finite
nonempty sets $E,F$ we write $E<F$ if $\max E<\min F$. A probability
vector is a nonnegative finitely supported vector of mass one. Roots,
products and inequalities between vectors on $\Gamma$ are coordinatewise.

We use the following form of the selection argument in
\cite[Sections 2 and 3]{WZ}. A proof is given in the appendix.
\begin{lemma}\label{coeff}
There are families $\calC_h$, $h\ge1$, of nonnegative finitely supported
unit vectors of $\ell_2(\Gamma)$ with
\begin{equation}\label{ortho}
 \norm{c}_\infty\le 2^{-h},\qquad
 \la c,c'\ra\le 2^{-\min(h,h')}\quad
 (c\in\calC_h,\ c'\in\calC_{h'},\ h\ne h').
\end{equation}
Fix $h$ and $0<\tau<1/4$. There is an integer $q=q_h$ and the following
procedure for successive probability vectors $\mu_i$.
One can produce infinitely many successive finite sets $F_l$ of indices.
At each step a bound $k_l$ is specified using only $h,\tau$ and earlier
choices. One may then pass to any infinite subsequence of the remaining
tail. The nonempty set $F_l$ is chosen from the first $k_l$ terms of this
subsequence. For \emph{any} $q$ of the sets so produced, with indices in $A$,
there exists $c\in\calC_h$ supported on the union of the corresponding
supports such that
\begin{equation}\label{spread}
 \left\|\sqrt{\frac1q\sum_{l\in A}\frac1{|F_l|}
                         \sum_{i\in F_l}\mu_i}-c\right\|_2<\tau.
\end{equation}
\end{lemma}

Let $\A_h$ consist of nonnegative rational vectors $\alpha$ of norm at
most one in $\ell_2(\Gamma)$ satisfying $\alpha\le 2c$ for some
$c\in\calC_h$. In particular
\begin{equation}\label{alph}
 \norm{\alpha}_\infty\le 2^{1-h},\qquad
 \la\alpha,\alpha'\ra\le 4\cdot 2^{-\min(h,h')}\quad(h\ne h').
\end{equation}
For $p\in\ell_2(\Gamma)$ we shall use
\begin{equation}\label{flat}
 \lim_{m\to\infty}\sup_{h\ge m,\ \alpha\in\A_h}
                 \la\alpha,|p|\ra=0.
\end{equation}
This follows by cutting $p$ at a fixed finite index and using \eqref{alph}
on the initial part.

\section{A norm on a semicircle}

Let $m$ be normalized Lebesgue measure on $\T$, let
$L=\{z\in\T:\operatorname{Re} z<0\}$ and $R=\{z\in\T:\operatorname{Re} z>0\}$.
On either semicircle we use the probability measure $\nu=2m$.
Functions take complex values. In the real construction we require, for all
boundary data, the symmetry $f(\bar z)=\overline{f(z)}$ and use real
scalars. The pairing of a row $b$ with a column $U$ on $L$ is
$\int_L bU\,d\nu$, with no conjugation. It is real under the symmetry
condition. We write
\[
                    [b,U]=\int_L |b(t)U(t)|\,d\nu(t).
\]
Spatial coordinates are indexed by $\N$. Vectors $U$ on $L$ have finitely
many nonzero coordinates in $L^2(L,\nu)$. We write $P_I$ for restriction
to a spatial interval $I$.

Put
\[
 \D=\{2^{4j}:j\ge6\},\qquad r_d=d^{-1/4}\quad(d\in\D),\qquad
 \Gamma=\{c_i:i\in\N\}\,\dot\cup\,\{a_d:d\in\D\}.
\]
Enumerate the two sets alternately in increasing order. Write $r$ for the
vector on $\Gamma$ with entries $r_{a_d}=r_d$ and $r_{c_i}=0$.
Then $\norm{r}_2\le\norm{r}_1=1/32$. Write $Q_E$ for restriction on
$\Gamma$, $Q_m$ for its first $m$ entries and $Q_{>m}=1-Q_m$.

\subsection{Groups and chains}
We specify a countable collection of possible data before defining the norm.
Take simple scalar functions on $L$ with rational complex values, using a
countable generating algebra of arcs invariant under reflection. We call
these functions elementary and use only symmetric ones in the real case.
Their $L^2$ unit ball is dense in the $L^2$ unit ball. Measurable scalar
functions of modulus at most one can be approximated almost everywhere by
elementary functions of modulus at most one. These assertions follow
by step function approximation and rational approximation. In the real
case one may reflect from the upper half of $L$.

A possible group $G$ consists of a label $h$, $\alpha\in\A_h$ and finite
rows $b_\gamma$ of elementary functions for $\gamma\in\supp\alpha$, and a finite nonempty spatial interval $J_G$ containing the support of
\[
                   g_G=\sum_\gamma\alpha(\gamma)b_\gamma.
\]
Write $h_G=h$, $\alpha_G=\alpha$ and use $\supp G=J_G$ throughout, also when the row is zero. Equality of groups includes all the data.
Take pairwise disjoint infinite subsets $H_d$ of $\N$, $\min H_d\ge d$,
leaving an infinite complement. Choose an injection $\sigma$ from all
$(d,G_1,\ldots,G_j)$, $1\le j<d$, into this complement, with value larger
than $d$, all the preceding labels and all indices in the preceding supports.
This is possible by enumeration. A $d$-chain consists of $G_1<\cdots<G_d$
in the order of supports, with
\begin{equation}\label{code}
 h_{G_1}\in H_d,\qquad h_{G_{j+1}}=\sigma(d,G_1,\ldots,G_j).
\end{equation}
Each label on a chain determines $d$, its own position and all earlier
groups. In particular two chains with a common label have identical groups
at every common label except possibly the largest.

\subsection{Admissibility}
At stage zero the available rows at $c_i$ are $b e_i^*$ with $b$ elementary
and $\norm b_2\le1$. These never change. At $a_d$ start with $\{0\}$.
A group is available if each of its rows is available at the corresponding
index. At each new stage retain old rows and at $a_d$ form rows
\begin{equation}\label{row}
 \sum_l t_l u_l\left(r_d\sum_{j=1}^d g_{G_{lj}}\right)P_{J_l}.
\end{equation}
Here $(J_l)$ is a finite family of successive finite intervals, the nonnegative rationals
$t_l$ satisfy $\sum_l t_l^2\le1$, $u_l$ are elementary scalar functions of
modulus at most one, and for each $l$ we take a $d$-chain of groups
available at the preceding stage. Take also all rational convex combinations
of these rows, old rows and zero. We call the unions over the stages $\B_\gamma$.
All the rows are elementary since $r_d$ is rational.
A group or chain available at some stage is called admissible.
Restriction of a row to an interval preserves availability, by intersecting
the $J_l$ with the interval. Any finite list of available rows is available
at a common stage.

For a vector $U$ put
\[
 \Psi(U)_\gamma=\sup_{b\in\B_\gamma}[b,U],\qquad
 \rho_d(U)=\Psi(U)_{a_d},\qquad N(U)=\norm{\Psi(U)}_2.
\]
We have $\Psi(U)_{c_i}=\norm{U_i}_{L^2(L)}$. At a chain coordinate,
\begin{equation}\label{variation}
 \rho_d(U)=\sup\left(\sum_l
    \left[r_d\sum_{j=1}^d g_{G_{lj}},P_{J_l}U\right]^2\right)^{1/2}
\end{equation}
with the intervals and admissible chains of \eqref{row}. Indeed the upper
bound follows by Cauchy--Schwarz. For the reverse inequality choose phases
making each integrand nonnegative, approximate them by the $u_l$ and use
density of the rational weights. At each coordinate the same supremum is
obtained with $\left|\int_L bU\,d\nu\right|$ in place of $[b,U]$.

\begin{lemma}\label{boundary}
The norm $N$ is finite and equivalent on each fixed finite spatial interval
to the Hilbert norm of the vector of $L^2$ functions. For successive intervals
$J_l$ one has
\begin{equation}\label{lower}
 \sum_l\Psi(P_{J_l}U)_\gamma^2\le\Psi(U)_\gamma^2,\qquad
 \sum_l N(P_{J_l}U)^2\le N(U)^2.
\end{equation}
Multiplication by a measurable scalar function of modulus at most one is
contractive. In the real case the multiplier must respect the reflection
symmetry.
For any admissible group,
\begin{equation}\label{groupest}
        [g_G,U]\le\la\alpha_G,\Psi(U)\ra\le N(U).
\end{equation}
\end{lemma}
\begin{proof}
For $U$ supported at one spatial coordinate the stage-zero norm is its
$L^2$ norm. In each test at most one interval and one group can contribute.
If the preceding stage norm is at most twice the $L^2$ norm, the next is
bounded by $(1+4\norm r_2^2)^{1/2}$ times that norm, by \eqref{row}.
This proves the upper bound by induction and the triangle inequality.
The coordinate part gives the lower bound. Combining interval tests inside
successive intervals gives \eqref{lower}, first for each $a_d$ by
\eqref{variation} and then by summation. The other assertions follow from
the definition.
\end{proof}

\section{Approximation on successive sets of indices}

Write $q_E(U)=\norm{Q_E\Psi(U)}_2$, with analogous notation for initial
segments and tails. On a finite spatial interval $I$ let $V_{\gamma,I}$ be
the $L^2$ closure of the rows in $\B_\gamma$ restricted to $I$, extended
by zero. Write $N^*$ for the dual norm under the integral pairing.
For a row supported on $I$ the norm can be computed on $I$, by
\eqref{lower}. In particular
\begin{equation}\label{phase}
                       [b,U]\le N^*(b)N(U)
\end{equation}
by multiplying $U$ by a phase.

\begin{lemma}\label{dual}
A row $b$ on $I$ is dominated, under the integral pairing in absolute value,
by $q_E$ if and only if
\begin{equation}\label{decomp}
 b=\sum_{\gamma\in E}\beta(\gamma)b_\gamma,\qquad
 \beta\ge0,\quad \norm\beta_2\le1,\quad b_\gamma\in V_{\gamma,I}.
\end{equation}
This holds also for infinite $E$.
\end{lemma}
\begin{proof}
The sets $V_{\gamma,I}$ are bounded closed convex subsets of a Hilbert
space. Boundedness follows from Lemma~\ref{boundary}, and convexity
from rational convexity before closure. Multipliers constant in $\F$ of
modulus at most one preserve the sets by approximation. Thus their
support functions on $I$ are $\Psi(\cdot)_\gamma$.
The sum in \eqref{decomp} converges in $N^*$ by Cauchy--Schwarz applied
to the tail of $\beta$, hence in $L^2$ by norm equivalence. The set of
sums is convex by combining coefficients first. It is weakly compact.
Indeed take the product of the weakly compact positive coefficient ball
and the weakly compact sets $V_{\gamma,I}$. For a fixed $U$ the tails
of the scalar pairings of the sums are bounded uniformly by
$q_{>m}(U)\to0$. Thus the summation map is weakly continuous.
The support function of the set of sums is $q_E$ by optimizing first over
the rows and then over $\beta$. Separation proves the assertion.
\end{proof}

\begin{lemma}\label{head}
For each $k$ there is $C_k<\infty$ such that for every $m$ and all $U$
supported sufficiently far out in the spatial coordinates, depending on
$k,m$, one has
\[
                 q_k(U)\le \tfrac18 N(U)+C_k q_{>m}(U).
\]
\end{lemma}
\begin{proof}
The tests $c_i$ among the first $k$ indices vanish on a sufficiently late tail.
In a test for $a_d$ among the first $k$ entries, consider one interval
$J$ and the first group meeting the support of $P_J U$. If there is no
such group the test on $J$ is zero. The first group contributes at most $r_d N(P_J U)$. If $\min\supp U\ge b$, all subsequent labels
are greater than $b$. By \eqref{alph} and \eqref{groupest}, each subsequent
group before multiplication by $r_d$ contributes at most
\[
                2^{1-b}\sqrt m\,N(P_J U)+q_{>m}(P_J U).
\]
Take the square sum over $J$ and use \eqref{lower}, also for $q_{>m}$.
Then sum in $\ell_2$ over these finitely many $d$. The first contributions
cost at most $\norm r_2 N(U)$. One can take
$C_k=(\sum_{a_d\text{ among the first }k}d^2r_d^2)^{1/2}$
and choose $b$ with $2^{1-b}\sqrt m C_k\le1/16$.
\end{proof}

\begin{prop}\label{move}
Let $I_i$ be successive spatial intervals and let $G_i$ be rows on $I_i$
with $N^*(G_i)\le1$. For any $0<\eta<1$ there are, on a subsequence,
successive nonempty finite intervals $E_i$ in $\Gamma$, a number $M\ge1$
and rows $B_i$ supported on $I_i$ such that
\begin{equation}\label{moveeq}
 N^*(G_i-MB_i)\le\eta,\qquad
 B_i=\sum_{\gamma\in E_i}\beta_i(\gamma)b_{i,\gamma}
 \quad\text{as in \eqref{decomp}}.
\end{equation}
\end{prop}
\begin{proof}
We first obtain an approximation with error $1/4$ on tails of $\Gamma$.
Represent the $G_i$ by Lemma~\ref{dual} with $E=\Gamma$ and pass to a
subsequence on which the coefficient vectors converge coordinatewise
to $p\in B_{\ell_2}$. Choose $k$ with $\norm{Q_{>k}p}_2<1/16$.
By a diagonal choice there are $m_i\to\infty$ such that the coefficient
norm on $(k,m_i]$ is at most $1/8$ and Lemma~\ref{head} holds on $I_i$
for $k,m_i$. Indeed each fixed $m>k$ works eventually.
For $U$ on $I_i$ this gives
\[
 \left|\int_L G_i U\,d\nu\right|
 \le q_k(U)+\tfrac18N(U)+q_{>m_i}(U)
 \le \tfrac14 N(U)+(C_k+1)q_{>m_i}(U).
\]
Hahn--Banach on the diagonal in the $\ell_1$ sum of the two seminormed
spaces, factoring out kernels, splits $G_i$ into rows dominated by the
last two summands. Both are continuous for $L^2$ on $I_i$.

Repeat on four times the first row, passing to further subsequences.
After $s$ steps the remaining error is at most $4^{-s}$ and the sum of
the other rows is dominated by $M q_{>l_i}$ with $M$ fixed and $l_i\to
\infty$, by taking the smallest of the finitely many cutoffs. Choose $s$
with $4^{-s}<\eta/2$. Apply Lemma~\ref{dual} to the sum divided by $M$,
and truncate each representation at a finite upper index with additional
error less than $\eta/2$ after multiplication by $M$. A subsequence makes
the resulting intervals successive.
\end{proof}

\section{Estimates for sums on the left semicircle}

The next estimates adapt \cite[Sections 6--9]{WZ} to \eqref{variation}.
A block is supported on a finite spatial interval. For successive blocks
$U_i$ with $N(U_i)\le B$, $B\ge1$, one can always arrange
\begin{equation}\label{glide}
 \norm{\Psi(U_i)-p-\xi_i}_2\longrightarrow0,\qquad
 \xi_i=Q_{E_i}\Psi(U_i),\quad E_1<E_2<\cdots,\quad p\ge0,\quad
 \norm p_2\le B .
\end{equation}
In fact, pass to a coordinatewise limit $p$ and choose cutoffs so that
the initial part is close to $p$, the new interval starts where the tail
of $p$ is small and the remaining tail of $\Psi(U_i)$ is small. If the
$E_i$ already contain prescribed successive finite sets, they may be
enlarged to do this after taking a subsequence. At each step choose the
next index so late that its prescribed set starts after the preceding
cutoff, and take the upper cutoff beyond its end.

\begin{lemma}\label{finite}
Suppose \eqref{glide} holds. Given $k\ge1$ and $0<\eps<1$, one can pass to
an infinite subsequence on which every sum $S=\sum_{i\in F} u_i U_i$,
$|F|\le k$, $\sum|u_i|^2\le1$, satisfies
\begin{equation}\label{finiteeq}
 \Psi(S)\le p+\sum_{i\in F}|u_i|\xi_i+4B r+e,\qquad
 e\ge0,\quad\norm e_2\le\eps,\qquad N(S)\le 3B .
\end{equation}
\end{lemma}

\begin{proof}
We may assume $\eps\le1/4$. Fix $d$ and $\lambda>0$. We first thin the sequence so that
\begin{equation}\label{fixed}
 \rho_d(S)\le
 \left(\sum_i |u_i|^2\rho_d(U_i)^2\right)^{1/2}
       +r_d(N(S)+B)+r_ddk\lambda .
\end{equation}
For each $i$ collect labels $h$ on $d$-chains for which some $\alpha\in\A_h$
satisfies $\la\alpha,\Psi(U_i)\ra>\lambda$. The number of these labels
is uniformly bounded. Indeed for $l$ distinct labels at least $h_0$, the
sum of the witnessing vectors has squared norm at most
$l+4l^2 2^{-h_0}$ by \eqref{alph}, while its pairing with $\Psi(U_i)$
exceeds $l\lambda$. Choose $4B^2 2^{-h_0}<\lambda^2/2$.
Adjoin to each collected label its preceding labels as given by
\eqref{code}, obtaining sets $T_i$ of uniformly bounded size. Pass to
an infinite subsequence with $T_i\cap T_j=D_0$ fixed for $i\ne j$.
For this elementary selection, if a point occurs infinitely often, retain
those sets, remove the point and induct on the size bound. Otherwise take
disjoint sets successively. Take all spatial supports beyond $D_0$.

Test $S$ as in \eqref{variation}. For an interval $J$ meeting just one
block $U_i$ use $|u_i|\rho_d(P_J U_i)$. At most $k-1$ intervals meet
two or more blocks, since each crosses a different gap between consecutive
blocks. Ignore intervals where no group meets the restricted blocks.
On each remaining crossing interval $J$ the first group meeting them costs
at most $r_dN(P_J S)$. Among all later groups at most one block index $i$
can have a pairing $[g_G,P_J U_i]>\lambda$. Otherwise the earlier of two
witnessing labels belongs to both sets $T_i$ and hence to $D_0$, whereas
it exceeds the support index of a coordinate of the first group meeting
a block. For this one exceptional $i$, restore the first group and subtract
it, bounding the remaining contribution by
\[
 |u_i|\rho_d(P_J U_i)+r_d |u_i|N(P_J U_i).
\]
The remaining terms cost at most $r_dd\sqrt{k}\lambda$. Taking the square
sum over the intervals, using \eqref{lower} separately for each $i$ and
for $S$, gives \eqref{fixed}.

Choose a finite cutoff $m$ with $\sqrt{k}\norm{Q_{>m}p}_2<\eps/4$.
Take all $E_i$ after $m$ and the errors in \eqref{glide} less than
$\eps/(8\sqrt{k})$. On the first $m$ coordinates use \eqref{fixed}
successively, choosing the last errors to have combined norm below
$\eps/4$. For $c_i$ the square sum term alone suffices.
The vector of square sum terms on this head is bounded by $Q_m p$
plus a vector of norm at most $\eps/8$, by the triangle inequality in
$\ell_2(F)$. On the tail use $\sum_i|u_i|Q_{>m}\Psi(U_i)$.
This gives \eqref{finiteeq} with $r(N(S)+B)$ in place of $4B r$.
Since the $\xi_i$ are disjoint, $N(S)\le 2B+\eps+(N(S)+B)/32$,
which gives $N(S)\le3B$ and proves \eqref{finiteeq}.
\end{proof}

\begin{lemma}\label{group}
Suppose \eqref{glide} holds and $B_i$ have representations as in
\eqref{moveeq} on these $E_i$, with $b_{i,\gamma}$ supported on the
interval $I_i$ of $U_i$. Set $P=p+20B r$.
For every $h$, $0<\eps<1$ and every tail there are nonnegative finitely
supported $u_i$ in that tail with $\sum u_i^2=1$, and $c\in\calC_h$
supported on $\bigcup_{u_i>0} E_i$, such that
\begin{gather}
 Z=\sum u_i U_i,\qquad
 \Psi(Z)\le P+2B c+e,\qquad \norm e_2<\eps,\quad N(Z)\le 16B ,
 \label{Z}\\
 N^*\left(g-\sum u_i B_i\right)<\eps .\label{g}
\end{gather}
Here $g$ is the row of an admissible group of label $h$ supported on
the interval hull of the selected $I_i$, taking this hull for $J_G$.
\end{lemma}
\begin{proof}
Choose probability vectors $\mu_i$ on $E_i$ majorizing
$(B^{-2}\xi_i^2+\beta_i^2)/2$, by adding any missing mass at one point.
Use Lemma~\ref{coeff} with $0<\tau<\eps/(20B)$. At step $l$, after
$k_l$ is known, thin by Lemma~\ref{finite} with $k_l,\tau$. Thus for
the resulting $F_l$,
\[
 W_l=|F_l|^{-1/2}\sum_{i\in F_l}U_i,\qquad
 D_l=|F_l|^{-1/2}\sum_{i\in F_l}\xi_i
\]
satisfy $N(W_l)\le4B$ and
$\Psi(W_l)\le p+D_l+4B r+e_l$, $\norm{e_l}_2\le\tau$, $e_l\ge0$.
Pass to coordinatewise limits $p'$ of $\Psi(W_l)$ and $e'$ of $e_l$.
Then $p'\le p+4Br+e'$ and $\norm{e'}_2\le\tau$, since $D_l$ are
successive. Arrange \eqref{glide} for $W_l$ with intervals $E'_l$ and
$\xi'_l=Q_{E'_l}\Psi(W_l)$. On a tail,
\[
                 \xi'_l\le D_l+v_l,\quad
 v_l=Q_{E'_l}(p+4Br+e_l),\qquad \norm{v_l}_2\le2\tau.
\]
Thin by Lemma~\ref{finite} with $q,\tau$ and bound $4B$.
Choose $q$ of these indices, forming $A$, and put $u_i=(q|F_l|)^{-1/2}$
for $i\in F_l$, $l\in A$, and zero elsewhere. The $v_l$ are disjoint.
The second application of \eqref{finiteeq} gives
\[
 \Psi(Z)\le p+20Br+\sum u_i\xi_i+e'',\qquad
 \norm{e''}_2\le4\tau,\qquad N(Z)\le16B.
\]
Put $\mu=\sum u_i^2\mu_i$. By \eqref{spread} choose $c$ with
$\norm{\sqrt{\mu}-c}_2<\tau$. Disjointness gives
$\sum u_i\xi_i\le B\sqrt{2\mu}$ and $\beta=\sum u_i\beta_i\le\sqrt{2\mu}$.
This proves \eqref{Z}. Truncate $\beta$ coordinatewise at $2c$.
The discarded vector has norm at most $\sqrt2\tau$. Approximate from
below by nonnegative rational entries to get $\alpha\in\A_h$ within
$3\tau$ of $\beta$ in $\ell_2$. By Lemma~\ref{dual}, changing these
coefficients costs at most $3\tau$ in $N^*$, since the sets $E_i$ are
disjoint. Approximate the finitely many remaining rows by available rows
in $L^2$ on their respective $I_i$, keeping those supports by interval
restriction. This gives \eqref{g}.
\end{proof}

\section{Comparison with other chains}

\begin{lemma}\label{compare}
In Lemma~\ref{group} suppose in addition that
\[
 [B_i,U_i]\le b\qquad (i\ge1).
\]
Then for every $n\in\D$, $0<\eps<1$ and every tail one can form $n$
successive averages $Z_j=\sum_{i\in F_j}u_i U_i$ of the form
\eqref{Z}, $\sum_{i\in F_j}u_i^2=1$, and an admissible $n$-chain
with rows $g_j$ satisfying \eqref{g} on the respective sets $F_j$, so that
\begin{equation}\label{compareeq}
 N\left(\sum_{j=1}^n Z_j\right)\le C\big(B\sqrt n+n^{3/4}(b+B\eps)\big)
\end{equation}
for an absolute constant $C$.
\end{lemma}
\begin{proof}
Choose a finite cutoff $m$ with $\norm{Q_{>m}P}_2<n^{-1/2}$.
Write $D_0$ for the finite set of lengths $d$ with $a_d$ in the first
$m$ positions. Choose $\kappa>0$ with
\[
             \left(\sum_{d\in D_0}(r_dd n\kappa)^2\right)^{1/2}\le1.
\]
By \eqref{flat} and \eqref{ortho} choose $H$ so large that if $h,h'\ge H$
are distinct, $\alpha\in\A_{h'}$ and $c\in\calC_h$, then
\[
                    \la\alpha,P+2Bc\ra\le \kappa/2 .
\]
Begin with a label in $H_n$ above $H$ and spatial supports beyond $H$.
Apply Lemma~\ref{group} successively, using \eqref{code} for the next
label. Use tolerances less than $\min(\eps/16,\kappa/2,1/n)$.
Denote by $J_j$ the hull of the selected $I_i$ for the $j$th
average. The $c$'s in \eqref{Z} have disjoint supports in $\Gamma$. With $h_j$ the selected
labels, we have
\begin{align}
 \left[g_j,Z_j\right]&\le b+B\eps,\label{match}\\
 \left[g_G,P_I Z_j\right]&\le\kappa \quad
     (h_G\ge H,\ h_G\ne h_j,\ I\text{ an interval}).\label{miss}
\end{align}
For \eqref{match} use \eqref{g} with the indicated tolerance,
$N(Z_j)\le16B$ and
\[
 \left[\sum_{i\in F_j}u_iB_i,Z_j\right]\le\sum_{i\in F_j}u_i^2[B_i,U_i]\le b.
\]
For \eqref{miss} use \eqref{Z}, \eqref{groupest} and interval contractivity.

Set $Z=\sum_j Z_j$. On the tail of $\Gamma$, by \eqref{Z},
\begin{equation}\label{ztail}
 q_{>m}(Z)\le n\norm{Q_{>m}P}_2+2B\sqrt n+1\le 4B\sqrt n.
\end{equation}
Fix $d\in D_0$ and a family of tests in \eqref{variation}.
Intervals $I$ meeting only one $J_j$ give a combined bound
$(\sum_j\rho_d(Z_j)^2)^{1/2}$ by \eqref{lower}. At most $n-1$ intervals
meet several $J_j$. In each such $I$ discard groups before the first
one whose interval meets $I\cap\bigcup_j J_j$. If there is no such
group the test gives zero. The contribution of this
first group is at most $r_dN(P_I Z)$. All subsequent labels exceed $H$.
Expand their evaluations over the $Z_j$, omitting zero terms with
$I\cap J_j=\varnothing$. Unequal labels cost at most
$r_dd n\kappa$ per interval by \eqref{miss}.

Equal labels require $d=n$. For each test interval there is at most
one exceptional pair at the largest common label. All other equal labels
give the very same group by \eqref{code}. At most two of the $J_j$
meeting $I$ are cut by its endpoints. These two pairs and the exceptional
pair cost at most $48B r_n$ in all per interval. For each remaining
pair use \eqref{match}. Since $J_j\subseteq I$ in that case, each $j$
is counted at most once over the entire family of intervals. Thus
\[
\begin{split}
 \rho_d(Z)\le{}&
 \left(\sum_j\rho_d(Z_j)^2\right)^{1/2}
  +r_d N(Z)+\sqrt n\,r_dd n\kappa\\
 &+\mathbf1_{\{n\}}(d) r_n\left(48B\sqrt n+n(b+B\eps)\right).
\end{split}
\]
Here \eqref{lower} bounds the square sum of the first groups.
At the $c_i$ coordinates the square sum over $j$ suffices. Summing
on the head and using \eqref{ztail} gives
\[
 N(Z)\le 69B\sqrt n+\norm r_2 N(Z)+n^{3/4}(b+B\eps).
\]
Absorb the middle term, using $\norm r_2\le1/32$.
\end{proof}

\section{The space at the centre}

For finite spatial support take analytic functions on the disc with
coordinates in $H^2$, identified with their boundary values. In the real
case require the symmetry specified in Section 3, or equivalently real
Taylor coefficients. We use $N(U)$ for the norm of the restriction to $L$
and $R(U)$ for the Hilbert norm on $R$, namely
\[
 R(U)^2=\int_R\sum_i |U_i(t)|^2\,d\nu(t).
\]
The same letter $R$ denotes the semicircle and the norm. Define
\begin{equation}\label{centre}
 \|x\|=\inf_{U(0)=x}
 \left(\frac{N(U)^2+R(U)^2}{2}\right)^{1/2}
 \quad(x\in c_{00}(\F)).
\end{equation}
Let $X$ be the completion. For $x$ on a finite interval $I$ the infimum
may be restricted to $I$, by \eqref{lower}. On this interval the boundary
norm is equivalent to the usual $L^2$ norm. The analytic subspace is
closed, evaluation at zero is continuous, and the infimum is attained
by weak compactness. In particular \eqref{centre} is a norm. The interval
projections are contractive, so the unit vectors form a bimonotone
Schauder basis.

We use the elementary outer function construction. If $0<w\le C$ on $\T$
and $\log w\in L^1(m)$, then
\[
 a(z)=\exp\int_{\T}\frac{\zeta+z}{\zeta-z}\log w(\zeta)\,dm(\zeta)
\]
is bounded analytic, has boundary modulus $w$ almost everywhere and
$a(0)=\exp\int\log w\,dm$. Indeed the real part of the integral is the
Poisson integral. Symmetric $w$ gives the required real symmetry.
Taking $w=s$ on $L$ and $w=1/s$ on $R$ preserves the centre. Minimizing
over $s>0$ yields
\begin{equation}\label{geom}
       \norm{U(0)}\le \sqrt{N(U)R(U)}.
\end{equation}
In particular a minimizing representative of $x$ has
$N(U)=R(U)=\norm{x}$.

\begin{prop}\label{uc}
For $x,y$ in the unit ball of $X$,
\[
       \left\|\frac{x+y}{2}\right\|^4\le 1-\frac{\norm{x-y}^4}{16}.
\]
\end{prop}
\begin{proof}
For finitely supported vectors choose minimizing representatives $U,V$.
By \eqref{geom}, $R(U-V)\ge\norm{x-y}^2/2$. Apply the parallelogram
identity on $R$ to obtain $R((U+V)/2)^2\le 1-\norm{x-y}^4/16$.
On $L$ the midpoint has norm at most one. Apply \eqref{geom} and pass
to the completion. The modulus estimate follows by concavity of
$t\mapsto t^{1/4}$.
\end{proof}

For an analytic row $G$ on a finite interval, with $H^2$ coordinates,
write $N^*(G)$ for its dual norm on $L$ and use $R(G)$ on $R$.
For any $y$ of finite support,
\begin{equation}\label{geodual}
                |G(0)y|\le \sqrt{N^*(G)R(G)}\,\norm y.
\end{equation}
Indeed, for a minimizing representative $V$ of $y$, the product $GV$
is in $H^1$ and has mean $G(0)y$. Multiply $V$ by the scalar outer
function just used and bound the two integrals by \eqref{phase} and
Cauchy--Schwarz. Infimizing gives \eqref{geodual}.

\begin{lemma}\label{sep}
Let $x,y$ be supported on a finite interval $I$, with $\norm x=1$ and
$a=\dist(y,\F x)>0$. There are an analytic column $U$ and an analytic
row $G$ on $I$, both with $H^2$ coordinates, such that
\begin{gather}
 U(0)=x,\qquad G(0)y=a,\qquad GU=0,\label{ann}\\
 N(U),R(U)\le 2e,\qquad N^*(G),R(G)\le 1.
\end{gather}
\end{lemma}
\begin{proof}
Choose $\lambda$ attaining the distance and put $v=(y-\lambda x)/a$.
Both $v$ and its image in the quotient by $\F x$ have norm one.
Pulling back a norming functional from this quotient gives a unit
functional $\phi$ on the interval with $\phi(x)=0$, $\phi(v)=1$.
On the analytic subspace of the boundary space in \eqref{centre},
$V\mapsto\phi(V(0))$ has norm one. Extend by Hahn--Banach and represent
the extension by $\int_\T GV\,dm$ for a row of $L^2$ functions. This uses
the equivalence of the two norms on $I$. In the real case the representing
row is symmetric by real Hilbert space duality. Testing on $z^j e_i$,
$j\ge1$, shows that all negative Fourier coefficients of $G$ vanish.
Testing on constants gives $G(0)=\phi$. Thus $G$ is analytic and
$(N^*(G)^2+R(G)^2)/2=1$ by duality of the two-term square sum.
By \eqref{geodual} both terms have norm one.

Let $F$ be a minimizing representative of $v$. Then
\[
    1=\int_\T GF\,dm\le\int_\T |GF|\,dm\le1
\]
by \eqref{phase}. Hence $GF$ is real and nonnegative almost everywhere.
An $H^1$ function with real boundary values is constant, by its Fourier
coefficients. Thus $GF=1$. Take a minimizing representative $A$ of $x$
and put $h=GA$. We have $h(0)=0$ and $\int_\T |h|\,dm\le1$.
Take the outer function $u$ of modulus $(1+|h|)^{-1}$. Then $u(0)\ge e^{-1}$
and both $u$ and $uh$ have supremum norm at most one, the latter by
the Poisson formula for $H^1$. Consequently
\[
                       U=\frac{uA-(uh)F}{u(0)}
\]
has the asserted bounds and satisfies \eqref{ann}.
\end{proof}

\section{Operators on subspaces}

\begin{prop}\label{block}
Let $x_i,y_i$ be supported on common successive spatial intervals $I_i$,
with $\norm{x_i}=1$ and $\inf_i\dist(y_i,\F x_i)=a>0$. Then
\begin{equation}\label{ratio}
 \sup_{\substack{t\in c_{00}(\R),\ 0\le t_i\le1}}
 \frac{\norm{\sum_i t_i y_i}}{1+\norm{\sum_i t_i x_i}}=\infty .
\end{equation}
\end{prop}
\begin{proof}
Use Lemma~\ref{sep} on each interval, obtaining $U_i,G_i$, and set $B=2e$.
Fix $0<\eta<1/64$. Apply Proposition~\ref{move} on $L$ to the rows $G_i$.
Take a further subsequence and enlarge $E_i$ as in \eqref{glide} for
$U_i$. Since $G_i U_i=0$ we have
\[
                 [B_i,U_i]\le B\eta/M .
\]
Choose $n\in\D$ with $M/\eta\le n^{1/4}<2M/\eta$.
Apply Lemma~\ref{compare} with $b=B\eta/M$ and $\eps=\eta/M$,
using $u_i$ for the resulting coefficients, zero outside the selected sets.
Thus $0\le u_i\le1$, $\sum_i u_i^2=n$. We obtain
\[
 N\left(\sum u_i U_i\right)\le C_1\sqrt n,\qquad
 R\left(\sum u_i U_i\right)\le B\sqrt n .
\]
The second inequality uses disjoint spatial intervals. Therefore
$\norm{\sum u_i x_i}\le C_2\sqrt n$ by \eqref{geom},
with constants independent of $\eta,M,n$.

Consider the analytic row $G=\sum u_i G_i$. On $R$, $R(G)\le\sqrt n$.
On $L$, \eqref{lower} implies
\[
 N^*\left(\sum_l b_l\right)\le\left(\sum_l N^*(b_l)^2\right)^{1/2}
 \quad\text{for rows on successive intervals}.
\]
Use this first on the $I_i$ for the errors in \eqref{moveeq}, then on
the $J_j$ for the errors in \eqref{g}. The selected $n$-chain satisfies
$N^*(r_n\sum_j g_j)\le1$ by \eqref{variation}. Thus
\[
 N^*(G)\le\eta\sqrt n+M\eps\sqrt n+M n^{1/4}\le3\eta\sqrt n .
\]
Since $G(0)(\sum u_i y_i)\ge an$, \eqref{geodual} gives
$\norm{\sum u_i y_i}\ge a\sqrt n/\sqrt{3\eta}$. Let $\eta$ decrease to
zero. This proves \eqref{ratio}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
It remains to prove \eqref{spc}. Let $T:Y\to X$ be bounded and suppose
$Y$ is infinite dimensional. Write $P_0=0$ and $P_m=P_{[1,m]}$ for $m\ge1$. Set
\[
 Y_m=Y\cap\ker P_m\cap\ker(P_mT),\qquad
 b_m=\sup_{\substack{u\in Y_m\\\norm u=1}}\dist(Tu,\F u),
\]
where the kernel of $P_mT$ is taken in $Y$. Each $Y_m$ is closed and
of finite codimension in $Y$. We claim $b_m\to0$.
Otherwise, since the $Y_m$ decrease, we can choose unit vectors $v_i$
in $Y_{m_{i-1}}$, starting at $m_0=0$, with distances bounded below
by a fixed positive number. After each choice take $m_i>m_{i-1}$ so
large that
\[
 x_i=P_{m_i}v_i/\norm{P_{m_i}v_i},\qquad y_i=P_{m_i}Tv_i
\]
approximate $v_i,Tv_i$ with summable errors and
$\inf_i\dist(y_i,\F x_i)>0$. For the latter assertion the minimizing
scalars for $x_i,y_i$ have modulus at most $2\norm{y_i}$.
For $0\le t_i\le1$ of finite support,
\[
 \left\|\sum t_i y_i\right\|
 \le\norm{T}\left\|\sum t_i x_i\right\|
   +\sum_i\big(\norm{y_i-Tv_i}+\norm T\norm{x_i-v_i}\big).
\]
This contradicts Proposition~\ref{block}.

We recall the scalar argument, cf.\ \cite[Lemma 5.1]{H}.
For each nonzero $v\in Y_m$ choose $\lambda_v$ with
$\norm{Tv-\lambda_v v}\le b_m\norm v$. For unit $x,y\in Y_m$ take
norming functionals for $x,y$ and choose a unit vector $w\in Y_m$
annihilated by both. Then
\[
 \norm{(\lambda_x-\lambda_{x+w})x+(\lambda_w-\lambda_{x+w})w}
       \le 4 b_m .
\]
Applying the functional for $x$ bounds the first coefficient by $4b_m$,
hence the second by $8b_m$. Comparing also with $y$ gives
$|\lambda_x-\lambda_y|\le24b_m$. Thus there is $\lambda_m$ with
$\norm{(T-\lambda_m\iota_Y)|_{Y_m}}\le25b_m$. Comparison on $Y_n$ for
$n\ge m$ shows that $(\lambda_m)$ is Cauchy. With $\lambda=\lim_m\lambda_m$,
$K=T-\lambda\iota_Y$ satisfies $\norm{K|_{Y_m}}\to0$.

For completeness let $0<\eps<1$ and choose $m$ with
$\norm{K|_{Y_m}}<\eps$. The image of $B_Y$ in the finite-dimensional
quotient $Y/Y_m$ has a finite $\eps$-net with representatives $v_j\in B_Y$.
For any $v\in B_Y$ choose $j$ and $w\in Y_m$ with
$\norm{v-v_j-w}<\eps$. Then $\norm w\le3$ and
$\norm{Kv-Kv_j}\le(3+\norm K)\eps$. This proves compactness.
The finite-dimensional case is immediate.
\end{proof}

\appendix
\section{Selection of the coefficients}\label{app}

Here are details for Lemma~\ref{coeff}. We use the entropy argument
of Odell and Schlumprecht \cite{OS} in the finite form used by Wang
and Zhu \cite{WZ}. For convenience we change the weight in the auxiliary
norm. Write $l(t)=\log_2(1+t)$ and $f(t)=16l(t)$. On real
$c_{00}(\Gamma)$ use the least norm satisfying
\[
 \norm v_S=\max\left\{\norm v_\infty,\
  \sup_{\substack{m\ge2\\ E_1<\cdots<E_m}}
             \frac1{f(m)}\sum_{j=1}^m\norm{Q_{E_j}v}_S\right\},
\]
where $E_j$ are finite intervals. Iterating from the supremum norm
gives increasing norms bounded by $\norm{\cdot}_1$. The limit satisfies
the equation and is $1$-unconditional. Denote the completion by $S$.
For successive dual unit ball elements of finite support,
$\norm{\sum_{j=1}^m v_j^*}_{S^*}\le f(m)$, by the defining inequality
on their support hulls.

\subsection{Finite selection}
Call $u$ an $m$-average if it is a positive unit vector in $S$ of finite
support which is a sum of $m$ successive nonzero positive vectors of norm
at most $2/m$. For $m\ge2$ and $0<\delta<1/4$ there is $k=k(m,\delta)$
such that for any $k$ successive probability vectors $\mu_i$ there are
a nonempty interval $F$ of indices, an $m$-average $u$ and a positive
$v\in B_{S^*}$ with
\begin{equation}\label{ent}
 \supp v\subseteq\supp u\subseteq\bigcup_{i\in F}\supp\mu_i,\qquad
 \left\|u\cdot v-|F|^{-1}\sum_{i\in F}\mu_i\right\|_1<\delta .
\end{equation}
The dot denotes coordinatewise multiplication.

For a probability vector $b$ let
\[
 H(b)=\max_{v\in B_{S^*},\ v\ge0}\sum_{\gamma\in\supp b}
                                     b(\gamma)\log v(\gamma)
\]
using natural logarithms. A maximizer exists by upper semicontinuity on
the finite support, and is strictly positive there. Choose it zero off
this support. For any positive $g\in B_{S^*}$ the right derivative in the
direction $g-v$ is nonpositive. Thus $w=b/v$ on the support, zero elsewhere,
satisfies $\norm w_S=v(w)=1$ by unconditionality.

Take $\xi>0$ with $4\sqrt{m\xi}<\delta$. Choose $s$ so large that
$\log f(m^s)<s\xi$ and put $k=m^s$. Starting with the interval of all
$k$ indices, divide each interval into $m$ equal consecutive children
until singletons are reached. Denote the mean probability on $F$ by $b_F$.
For any parent $F$ the difference
\[
     \frac1m\sum_{J\ \mathrm{child\ of}\ F}H(b_J)-H(b_F)
\]
is nonnegative by convexity. Summing these differences with weights
$|F|/k$ gives the telescoping sum
\[
             k^{-1}\sum_{i=1}^{k} H(\mu_i)-H(b_{[1,k]})\le\log f(k).
\]
Indeed one may test the last maximum on the sum of the $k$ successive
maximizers divided by $f(k)$. Each level has total weight one.
Choose a parent where the difference is at most $\xi$.

Write $b_j$ for its child probabilities, factor $b_j=w_j\cdot v_j$
as above and take $v$ maximizing for the parent. Put $q_j=w_j\cdot v$.
The $m$ nonnegative differences
$H(b_j)-\sum_\gamma b_j(\gamma)\log v(\gamma)$ sum to at most $m\xi$,
where the sums are over the respective supports. Each is
$\sum b_j\log(b_j/q_j)$. Since $\norm{q_j}_1\le1$, using
$-\log t\ge 2(1-\sqrt t)$ gives
\[
 \norm{\sqrt{b_j}-\sqrt{q_j}}_2^2\le m\xi,\qquad
 \norm{b_j-q_j}_1\le2\sqrt{m\xi}.
\]
Consequently $A=\norm{\sum_jw_j}_S$ lies between
$\sum_j v(w_j)\ge m(1-2\sqrt{m\xi})$ and $m$. Now $u=A^{-1}\sum w_j$
is an $m$-average. Replacing $1/A$ by $1/m$ in $u\cdot v$ costs at
most $1-A/m$ in $\ell_1$, which proves \eqref{ent}.

\subsection{Rapid growth}
For a list $u_1<\cdots<u_p$ of $m_i$-averages require
\begin{equation}\label{growth}
 l(m_1)\ge 16p^2,\qquad
 l(m_{i+1})\ge 16p^2|\supp u_i|^2 .
\end{equation}
The $m_i$ and support sizes strictly increase. Sublists satisfy the same
conditions with their own length. If $U=\sum_{i=1}^p u_i$, then
\begin{equation}\label{ris}
 \frac1{f(m)}\sum_{j=1}^m\norm{Q_{E_j}U}_S\le 2+\frac{4p}{f(m)},
       \qquad \norm U_S\le\frac{4p}{l(p)}
\end{equation}
for any successive intervals $E_1,\ldots,E_m$, $m\ge2$.
For $m_i>m$ the $m_i$ pieces and the $m$ intervals have at most
$m_i+m-1$ intersecting pairs of hulls, so the sum of restricted norms
for $u_i$ is at most $4$. If $t$ is the last index with $m_t\le m$,
the sum for $u_t$ is at most $f(m)$ and for $i<t$ it is at most
$|\supp u_i|\le\sqrt{l(m)}/(4p)$. This proves the first assertion,
also when there is no such $t$.

For the second assertion use induction on $p$. Set $\chi(0)=0$,
$\chi(t)=t/l(t)$ for $t>0$. This function is increasing and concave
on the positive half-line by differentiation, and the extension at zero
preserves concavity. If $m\ge\sqrt p$, the first bound of \eqref{ris}
is at most $2+\chi(p)/2\le4\chi(p)$. Otherwise, if an interval contains
all the supports the test is at most $\norm U_S/f(2)$. In the remaining
case let $p_j<p$ count the full supports in $E_j$. At most two other
supports are cut there. Induction and concavity bound the test by
\[
 \frac{4\sum_j\chi(p_j)+2m}{f(m)}
 \le\frac{4p/l(p/m)+2m}{f(m)}
 \le 4\chi(p).
\]
The last inequality uses $l(p/m)\ge l(p)/2$, $l(p)\le2\sqrt p$ and
$f(m)\ge16$. The supremum norm is at most one, completing the induction
from $p=1$.

\subsection{The families}
Choose strictly increasing integers $q_h\ge2$ with
\[
 \sqrt{2/q_h}\le2^{-h},\qquad
 1536 f(q_h)/q_h\le4^{-h},\qquad f(q_{h+1})\ge q_h .
\]
For $p=q_h$ take lists satisfying \eqref{growth} and positive
$v_i\in B_{S^*}$ supported on $\supp u_i$ with $v_i(u_i)\ge1/2$.
With $U=\sum u_i$, $V=\sum v_i$ let $\calC_h$ consist of all
\[
                          c=\sqrt{(U\cdot V)/V(U)} .
\]
The norm and the coordinate bound follow from $V(U)\ge p/2$.
For a second list of length $q=q_{h'}$, $h'>h$, use primes.
By \eqref{ris} on the support hulls of the second list,
\[
 V'(U)\le 2 f(q)+4p\le6 f(q),\qquad
 V(U')\le 4 f(p)q/l(q).
\]
Cauchy--Schwarz gives
$\la c,c'\ra^2\le V'(U)V(U')/(V(U)V'(U'))\le1536 f(p)/p$,
as required.

Finally, choose $0<\delta<\tau^2/2$. At step $j$ choose $m_j$ by
\eqref{growth} with $p=q_h$ and the preceding support, and announce
$k_j=k(m_j,\delta)$ from \eqref{ent}. After any thinning use \eqref{ent}
to obtain $F_j,u_j,v_j$. Every $q_h$ of the resulting pairs satisfy
\eqref{growth}. Their mean product differs from the mean of the selected
probabilities in $\ell_1$ by less than $\delta$. Normalizing the product
to mass one costs at most another $\delta$. Since
$(\sqrt s-\sqrt t)^2\le |s-t|$ for $s,t\ge0$, this proves \eqref{spread}
and Lemma~\ref{coeff}.

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text.

\end{document}